%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\hypersetup{pdftitle={Uniform quadratic control of the centering gap near the affine-regular hexagon},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\PaperTitle{Uniform quadratic control of the centering gap near the affine-regular hexagon}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{3 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(V(K)\) be the vertex index of an origin-symmetric planar convex body,
and let \(W(K)\) restrict the enclosing polygons to quadrilaterals centered
at the origin. We give a proof, conditional on the earlier hexagon minimum,
pentagon bound and complete quadrilateral equality classification, of a uniform estimate
\(0\le W(K)-V(K)\le C(d_{\rm BM}(K,H)-1)^2\) for all genuine
origin-symmetric octagons sufficiently near the affine-regular hexagon \(H\).
The constants are independent of the octagon and cover multiscale approaches
in which an inserted vertex moves toward an edge endpoint at a different
rate from the body's geometric error. The proof matches lower bounds for
every actual minimizer with centered upper enclosures. Global lower gauge
wedges, full-objective clipping and polar comparisons adapt the earlier
first-order analysis~\cite{NoLinearGap}, with error bounds made uniform as
contacts degenerate. The exponent \(2\) is optimal conditional additionally
on the earlier positive quadratic-gap family. No effective numerical constant
or radius is asserted.
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidate theorems,
conditional on the stated earlier candidate results for the hexagon;
sharpness also uses an earlier family theorem. Adversarial AI reviews and
exact finite checks support specified arguments and enclosure predicates;
the report identifies the reviewed editions and checked corrections. These checks do not mechanically certify
the continuous arguments or their imported premises. The human or mechanical
verification needed to treat the conclusions as established is incomplete.
No qualified human mathematical examination or formal proof verification is
documented.}

\input{math.tex}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The estimate is local in linear Banach--Mazur distance and concerns genuine
origin-symmetric octagons with eight actual vertices. Its constant and radius
are uniform over that neighborhood. The proof permits arbitrary multiscale
approaches, but does not determine the best constant, an effective radius,
exact values of either index on a general nearby octagon, equality of the two
indices or centeredness of unrestricted optimizers. The sharp-order corollary
uses the separate candidate family theorem stated there. More vertex pairs
or curved bodies require a new coverage and cost comparison.

\paragraph{Research standard, evidence and trust base.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and
readability companion~\cite{Readability}. The principal bound and imported
hexagon results retain candidate status. The written proof supplies
localization, complete geometric coverage, uniform neighborhoods, Taylor
control and actual-minimum comparison. Exact finite checks support specified
identities, incidence lists and containment repairs; they do not mechanically
prove those continuous arguments. The accompanying Public Research Assurance
Record maps claims, evidence and remaining assurance. This protocol is not
external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, exact checking
and exposition. ChatGPT (OpenAI) reviewed a precursor research-proof note;
Claude (Anthropic) provided adversarial AI review of an earlier complete
manuscript and its exposition. The report identifies the examined editions,
actual contexts and checked corrections. Robert Barritz directed the
work, commissioned checks and review, and retains release and correction
responsibility. No qualified human mathematical examination is documented.
AI assessment is not evidence of human mathematical understanding.

\paragraph{Tool and Computational Resource Disclosure.}
Python with SymPy, rational arithmetic and exact arithmetic in
\(\mathbb Q(\sqrt2)\) checks named identities and enclosure predicates.
Reviewer-written calculations independently reconstruct contact variations,
edge incidences and exact omitted-contact excesses. The supporting programs
use shared mathematics and, where identified, shared geometry routines.
The core finite replay requires no numerical solver, accelerator, network
or external AI service. An optional reviewer exploration used local numerical
optimization; it is separate from the exact supporting checks. The report
records implementations, versions, actual execution scope and resource evidence.

\paragraph{Reproducibility and supporting material.}
The accompanying support and report are identified by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_UNIFORM_QUADRATIC_SUPPORT_V1_20261103.zip}\\
\nolinkurl{report/PLANAR_UNIFORM_QUADRATIC_VERIFICATION_REPORT_V1_20261103.pdf}.
\end{quote}
The support's \texttt{README.md} and \texttt{verify\_support.py} distinguish
integrity from finite mathematical replay. It contains the article sources,
dependency papers, exact checks, the received reviews and the
assurance record. Hashes bind editions, rather than establish correctness.

\par\medskip\noindent\begin{minipage}{\textwidth}
\paragraph{Reuse and corrections.}
Original text, code and data are offered under CC0~1.0 Universal; cited works
and software retain their applicable rights. Reports may be submitted at
\mbox{\url{https://tally.so/r/XxVr7O}}, identifying the edition and affected statement.
Robert Barritz retains correction responsibility. Released editions will be
preserved, with substantive corrections linked to the versions they affect
under the response process recorded in the support.
\end{minipage}

\end{document}

%% file: math.tex
\section{Introduction and statement}\label{sec:introduction}

For an origin-symmetric planar convex body \(K\) with nonempty interior, let
\[
 N_K(x)=\inf\{t>0:x\in tK\}
\]
be its gauge. The vertex cost of a convex polygon \(P\) containing \(K\) is
\[
 c_K(P)=\sum_{x\in\operatorname{vert}P}N_K(x).
\]
Only distinct actual extreme vertices are counted. The vertex index and its
centered-quadrilateral restriction are
\begin{align}
 V(K)&=\inf_{P\supset K}c_K(P),\label{eq:V}\\
 W(K)&=\inf_{\substack{P\supset K,\ P=-P\\
                      \#\operatorname{vert}P=4}}c_K(P).\label{eq:W}
\end{align}
The first infimum allows all finite enclosing polygons. Thus \(V(K)\le W(K)\).
We use the linear Banach--Mazur distance
\begin{equation}\label{eq:BM}
 d_{\rm BM}(K,H)=
 \inf\{\lambda\ge1:H\subset AK\subset\lambda H,\ A\text{ invertible}\}.
\end{equation}

Write
\begin{equation}\label{eq:constants}
 H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\},\qquad
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad C_*=3+2\rho.
\end{equation}
Selected octagon families have \(V<W\), with a positive quadratic
gap~\cite{QuadraticGap}. The first-order result in \cite{NoLinearGap} shows that the derivatives
of \(V\) and \(W\) agree along every fixed linear four-pair path from \(H\).
For a fixed generic direction it also gives a quadratic remainder. Those
estimates do not provide a common constant when the direction changes with
the scale, for example when an inserted vertex approaches an endpoint of a
hexagon edge while its outward displacement vanishes at a different rate.
The present result controls this entire neighborhood.

\paragraph{Relation to the first-order argument.}
The corner relaxations and ordinary transverse reset below adapt
\cite[Section~3, Lemma~3.1 and equations~(6), (9)--(10)]{NoLinearGap}.
The full-objective clipping principle, factored edge-normal comparison and
radial square likewise follow
\cite[Section~4.2 and equations~(5), (12), (27)]{NoLinearGap}.
We give the needed arguments here. The new issue is one error bound as the
contact ratio and insertion point vary with the geometric scale. We retain
the ratio until after clipping, discard an unsafe normal before expansion,
repair the centered uppers uniformly, and order the neighborhood choices
with the anchor bound independent of the edge cutoff.

We retain the following earlier candidate results as explicit conditional
premises:
\begin{enumerate}
\item[(H1)] \(V(H)=W(H)=C_*\), and every genuine five-vertex enclosure of \(H\)
costs at least \(6\)
\cite[Theorem~1.1 and Section~5]{Hexagon}.
\item[(H2)] Up to cyclic vertex labels, every minimum quadrilateral enclosure
of \(H\) belongs to one of the three families \(R^j\overline P(Q,S)\),
\(j=0,1,2\), where
\begin{equation}\label{eq:equality}
 \begin{gathered}
 R(x,y)=(x-y,x),\qquad Q,S\ge1,\qquad z=Q+S=T,\\
 \overline P(Q,S)=
 \left(
 \left(\frac z{z-1},\frac S{z-1}\right),(0,Q),
 \left(-\frac z{z-1},-\frac Q{z-1}\right),(0,-S)
 \right).
 \end{gathered}
\end{equation}
This is the complete equality-family statement of
\cite[Lemma~3.1]{FirstOrder}, including its endpoints and noncentral members.
\end{enumerate}
The unrestricted value in (H1), not only its centered version, is used below.
It corrects the value \(6\) asserted for affine-regular hexagons in the abstract
and Remark~2 after Theorem~4.1 of \cite{BL}. Neither earlier premise is
re-proved here.

\begin{theorem}\label{thm:main}
Assume \textup{(H1)--(H2)}. There are constants \(C<\infty\) and
\(\delta_0>0\) such that every genuine origin-symmetric planar octagon \(K\)
with \(\delta=d_{\rm BM}(K,H)-1<\delta_0\) satisfies
\begin{equation}\label{eq:main}
 0\le W(K)-V(K)\le C\delta^2.
\end{equation}
\end{theorem}

Here genuine means that the body has eight actual vertices. The constants
are common to all such bodies; no path, lower bound on a short edge or fixed
limiting insertion point is assumed. We do not give numerical values of
\(C,\delta_0\). The theorem does not assert exact equality or centeredness of
actual unrestricted minimizers. The earlier positive quadratic-gap family
makes the exponent \(2\) optimal, conditional on that additional family
theorem; see Corollary~\ref{cor:sharp}.

The proof compares \emph{actual minima}. After normalizing the body at
geometric scale \(h\), compactness places every unrestricted minimizer near
the full family \eqref{eq:equality}. Necessary side inequalities reduce its
cost to two radial variables. For each orientation the resulting lower cost
has a first-order term whose centered value is no larger, and a feasible
centered enclosure matches that value up to \(O(h^2)\). Two uniformity
problems require care. Near an inserted edge endpoint, an exact sign
comparison discards the normal with a small denominator before expansion.
At a split vertex, one must clip the \emph{full} lower objective, rather
than its smooth part, before eliminating a ratio of vanishing coordinates.
Quadratic growth in the remaining radial sum then absorbs arbitrary radial
drift. This comparison, not a claim that optimizers become centered, yields
\eqref{eq:main}.

\section{Metric control, minima and geometric charts}\label{sec:geometry}

\begin{lemma}[Metric comparison]\label{lem:metric}
Invertible linear maps preserve both indices. If
\((1-r)K\subset L\subset(1+r)K\), \(0<r<1\), then, for \(I=V,W\),
\begin{equation}\label{eq:metric}
 \frac{1-r}{1+r}I(K)\le I(L)\le\frac{1+r}{1-r}I(K).
\end{equation}
Both indices are uniformly locally Lipschitz in Hausdorff distance near \(H\).
\end{lemma}

\begin{proof}
The identity \(N_{AK}(Ax)=N_K(x)\) transports each admissible enclosure and
its cost. Dilating an enclosure of \(K\) by \(1+r\) encloses \(L\), and
\(N_L((1+r)x)\le(1+r)N_K(x)/(1-r)\). This proves the upper bound;
reverse the sandwich for the lower bound. Centered quadrilaterals remain
centered. The corresponding comparison for \(V\) is also recorded in
\cite[Lemma~3.5]{BL}.

All bodies sufficiently near \(H\) have a common positive inradius and a
uniform index upper bound from a fixed enlarged centered quadrilateral.
Support functions convert Hausdorff error \(t\) into inclusions with
\(r=O(t)\). Equation~\eqref{eq:metric} gives the uniform Lipschitz estimate.
\end{proof}

\begin{lemma}[Uniform localization]\label{lem:localization}
Under \textup{(H1)--(H2)}, both minima are attained for all bodies sufficiently
near \(H\). Every actual unrestricted minimizer is then a quadrilateral.
Its cyclic vertex list approaches the compact union \eqref{eq:equality},
uniformly over these bodies. Centered limits have \(Q=S=B\).
\end{lemma}

\begin{proof}
A triangle containing a symmetric body costs at least \(6\). Indeed, write
\(0=\sum_{i=1}^3\lambda_i p_i\), with positive barycentric weights summing to
one. The \(i\)-th barycentric coordinate of
\(-p_i/N_K(p_i)\in K\) is
\(\lambda_i-(1-\lambda_i)/N_K(p_i)\), so
\(N_K(p_i)\ge1/\lambda_i-1\). Summing and using
\(\sum_i1/\lambda_i\ge9\) proves the claim. Every actual extreme vertex of an
enclosure has gauge at least one, since an interior point of \(K\) is interior
to that enclosure. Six or more vertices therefore also cost at least \(6\).

A slightly enlarged centered optimum for \(H\) has cost tending to \(C_*<6\)
for bodies tending to \(H\). Minimizing lists can consequently be taken with
four or five vertices and bounded coordinates. A convergent subsequence still
encloses the body; deleting redundant or merged limit slots does not increase
cost. This proves attainment. For centered enclosures the bounded opposite
pairs cannot become dependent while containing a body with a fixed positive
inradius, so their limit is a genuine centered quadrilateral.

Now take any sequence of actual unrestricted minimizers for \(K_n\to H\).
Pass to a fixed list length and a convergent subsequence. Uniform convergence
of gauges on bounded sets, together with Lemma~\ref{lem:metric}, makes its
limiting slot sum \(C_*\). A redundant or merged limiting slot still costs
at least one. Deleting it would yield an enclosure of \(H\) of cost at most
\(C_*-1\), contrary to (H1). A genuine limiting triangle or pentagon costs
at least \(6\), also impossible. The limit is a minimum quadrilateral of
\(H\), and (H2) applies. A sequence outside a fixed neighborhood of the
compact equality union would contradict this subsequence argument. A member
of that union is centered exactly when \(Q=S=B\).
\end{proof}

For the moment assume a normalized sandwich
\begin{equation}\label{eq:sandwich}
 (1-h)H\subset K\subset(1+h)H,\qquad 0<h<h_0.
\end{equation}
All constants in \(O(h)\) and \(O(h^2)\) below are uniform over bodies in this
sandwich. They may depend on a large constant \(M\), once it has been fixed,
and on subsequently fixed neighborhoods. They never depend on a path.

\begin{lemma}[Two uniform charts]\label{lem:charts}
There are fixed constants \(A_0,A_M\) and a sufficiently large fixed \(M\)
such that every genuine octagon satisfying \eqref{eq:sandwich}, after a
symmetry of \(H\), sign and label choices, and a further linear map
\(I+O(h)\), has the form
\[
 K=\operatorname{conv}\{\pm e_1,\pm e_2,\pm v,\pm w\}
\]
with one of the following coordinate descriptions:
\begin{equation}\label{eq:split}
 \begin{gathered}
 v=(1+a,1+b),\qquad w=(-1+g,d),\\
 |a|+|b|+|g|+d\le A_Mh;
 \end{gathered}
\end{equation}
\begin{equation}\label{eq:edge}
 \begin{gathered}
 v=(1+a,1+b),\qquad w=(1+c,\sigma),\\
 |a|+|b|+|c|\le A_0h,\qquad Mh\le\sigma\le1-Mh.
 \end{gathered}
\end{equation}
The cyclic half-orders are respectively \(e_1,v,e_2,w\) and
\(e_1,w,v,e_2\). In \eqref{eq:split}, exact convexity gives
\begin{equation}\label{eq:split-cone}
 d-g>0,\qquad (1+b)g-ad>0,\qquad
 d>0,\qquad \frac a{1+b}<\frac gd<1.
\end{equation}
The constant \(A_0\) is independent of \(M\).
\end{lemma}

\begin{proof}
The forms \(2x-y,-x+2y,x+y\) uniquely maximize on \(H\) at
\(e_1,e_2,(1,1)\), respectively, each with value \(2\). For any one of these
forms \(f\), with assigned vertex \(v_0\), there is a constant \(A\) such that
\[
 |u-v_0|\le A(2-f(u)),\qquad u\in H.
\]
It suffices to check the other five vertices, then use convex combinations.
Choose an actual maximizing vertex \(x\) of \(K\). Its normalized point
\(x/(1+h)\in H\) has deficit at most \(4h/(1+h)\). Thus the three assigned
actual vertex pairs are \(O(h)\) from their distinct \(H\) pairs.

Their six-point hull \(H_0\) is \(O(h)\) from \(H\), and the inradius bound
gives \((1-A'h)H\subset H_0\). The fourth pair is outside \(H_0\), by
extremality, and lies in \((1+h)H\). Its radial projection onto the boundary
of \(H\) is therefore \(O(h)\) away. A symmetry of \(H\) moves an edge
containing that projection to \([e_1,(1,1)]\). Normalize the two anchors near
\(e_1,e_2\) by the inverse of their column matrix. This map is \(I+O(h)\).
The other coordinates become
\[
 v=(1+a,1+b),\qquad w=(1+c,\sigma),\qquad
 |a|+|b|+|c|\le A_0h,\quad -A_0h\le\sigma\le1+A_0h.
\]
The constants are uniform because the initial choices are finite.

If \(Mh\le\sigma\le1-Mh\), then
\(\det(e_1,w)>0\) and \(\det(w,v)=1-\sigma+O(h)>0\) for sufficiently
large \(M\). The separated anchor directions give the edge order in
\eqref{eq:edge}. Otherwise \(w\) is \(O_M(h)\) from an endpoint of this
edge. For the endpoint \(e_1\) use
\(F_e=\left(\begin{smallmatrix}-1&1\\0&1\end{smallmatrix}\right)\),
which sends \((e_1,(1,1),e_2)\) to \((-e_1,e_2,(1,1))\).
For endpoint \((1,1)\) use
\(F_u=R^2=\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)\),
which sends the same triple to \((e_2,-e_1,-(1,1))\).
Both preserve \(H\). The old \(e_2\) anchor, or its negative in the
second case, supplies the new diagonal anchor; the old diagonal anchor
or old \(e_1\) anchor supplies the new \(e_2\) anchor, respectively.
Of the two actual vertices near the selected endpoint,
choose the later counterclockwise one as the fixed \(-e_1\) representative.
Normalize that pair and the independent anchor near \(e_2\) by another
\(I+O(h)\) map. This gives \eqref{eq:split} with the stated order and
uniform \(A_M\). We keep the original \(h\) as the scale after these maps.

The two small consecutive turns in the split chart are \(d-g\) and
\((1+b)g-ad\), both positive. Their sum with weights \(1+b,1\) is
\((1+b-a)d>0\). This proves \eqref{eq:split-cone}. In particular \(g/d\)
can be slightly negative; replacing its exact lower bound by zero is
unnecessary.
\end{proof}

\section{Lower bounds near the equality family}\label{sec:lower}

The two corners retained in a lower relaxation will be denoted \(q,s\);
the scalar edge position is always \(\sigma\). Put
\[
 z=Q+S,\qquad L=z-1,\qquad G(z)=z+\frac{2z}{z-1}.
\]
The identity
\begin{equation}\label{eq:radial-square}
 G(z)-C_*=\frac{(z-T)^2}{z-1}
\end{equation}
will control radial drift.

Choose the radial neighborhoods in coordinates \((z,Q-S)\), not as a
rectangle in \((Q,S)\). More precisely, use a small outer neighborhood
\begin{equation}\label{eq:radial-collar}
 |z-T|\le\kappa,\qquad |Q-S|\le\rho-1+\kappa,
\end{equation}
and a smaller inner version. Take \(\kappa\) so small that
\begin{equation}\label{eq:L-window}
 \frac74<L^2<\frac94.
\end{equation}
Then \(Q,S\ge1-\kappa>0\), but either raw variable may be below one.
There are also independent small outer and inner transverse intervals.
This restriction on \(z\) is important for the plateau slopes below.
An axis-parallel rectangle containing both ends of the equality segment
would also contain \((Q,S)=(1,1)\), where those slope estimates need not hold.

\subsection{Necessary star bounds}

A contact list \((h_A,h_B,h_C,h_D)\) assigns these body points to the four
sides \(pq,qr,rs,sp\). Fix \(q,s\), and set
\begin{equation}\label{eq:relaxed-stars}
 p^*=(qh_A)\cap(sh_D),\qquad r^*=(qh_B)\cap(sh_C),
\end{equation}
where \((uv)\) is the line through \(u,v\). These relaxed intersections need
not enclose the body. Their purpose is a lower bound for the actual stars
\(p,r\).

Pull back a limiting orientation by \(R^j\). At zero transverse coordinates
the necessary directed side inequalities are
\begin{equation}\label{eq:corner-ineq}
 \begin{aligned}
 (Q-1)p_x+p_y&\ge Q,& Sp_x-p_y&\ge S,\\
 -Qr_x+r_y&\ge Q,& (1-S)r_x-r_y&\ge S.
 \end{aligned}
\end{equation}
The determinants of the two coefficient pairs are \(-L,L\). Adding each
pair with weights \(1/L\) selects \(p_x\) and \(-r_x\), respectively.
Both dual weights stay positive, even at \(Q=1\) or \(S=1\), and remain
uniformly positive on the fixed neighborhoods after perturbation. Thus
the selected polar form at an actual star is at least its value at the
corresponding relaxed intersection. Independent contact choices at the
two stars can be maximized independently. This uses necessary inequalities
on the actual enclosure, not feasibility of the relaxed polygon.

\subsection{The ordinary transverse reset}

For two linearly independent actual polar forms \(\ell_1,\ell_2\), use
\begin{equation}\label{eq:cusp-coordinates}
 \begin{aligned}
 Q&=\tfrac12(\ell_1+\ell_2)\cdot q,&
 \xi&=(\ell_1-\ell_2)\cdot q,\\
 S&=-\tfrac12(\ell_1+\ell_2)\cdot s,&
 \zeta&=(\ell_1-\ell_2)\cdot s.
 \end{aligned}
\end{equation}
Whether or not other forms are active, one has the global lower bounds
\begin{equation}\label{eq:lower-wedge}
 N_K(q)\ge Q+\tfrac12|\xi|,\qquad
 N_K(s)\ge S+\tfrac12|\zeta|.
\end{equation}
Only a lower wedge is required; no exclusive-active-pair assertion is made.

At the unperturbed cusp,
\(q=(\xi,Q+\xi/2)\), \(s=(\zeta,-S+\zeta/2)\). Differentiating the two
contact intersections at \(\xi=\zeta=0\) gives
\begin{equation}\label{eq:transverse-cancellation}
 dp_x^*=dr_x^*
 =-\frac{(Q-\tfrac12)d\xi+(S-\tfrac12)d\zeta}{L^2}.
\end{equation}
For example, the positive-star equations before resetting are
\[
 \begin{aligned}
 (Q-1+\xi/2)p_x^*+(1-\xi)p_y^*&=Q-\xi/2,\\
 (S-\zeta/2)p_x^*+(\zeta-1)p_y^*&=S-\zeta/2.
 \end{aligned}
\]
Their differential and the analogous negative-star system give
\eqref{eq:transverse-cancellation}. Hence the selected star sum
\(p_x^*-r_x^*\) has zero transverse derivative throughout the radial
neighborhood, not only at \(z=T\).

The ordinary branch inventory is collected below; the forms are defined in
Sections~\ref{sec:split} and~\ref{sec:edge}. The displayed star forms act at
the two positive stars \(p^*,-r^*\).
\[
\begin{array}{c|c|c|c}
\text{chart and }j&\text{lower polar pair}&q&\text{positive star forms}\\ \hline
\text{split }0&(n_1,n_2)&Qe_2&n_0\\
\text{split }2&(-n_0,-n_1)&-Qv&n_2\\
\text{edge }0&(n_1,n_2)&Qe_2&n_l\text{ or }n_u\\
\text{edge }1&(n_2,-n_l)&-Qe_1&n_1\\
\text{edge }2&(-n_u,-n_1)&-Qv&n_2
\end{array}
\]
Each split row has four independent coalescing-contact branches. Edge row
\(0\) has at most four independent star-form branches; the other edge rows
have one each. Split row \(1\) is the separate plateau case below.

The contact matrices and coordinate maps have nonzero determinants,
and the dual coefficients have positive limits on the compact radial collar;
the pulled-back corner determinants tend to \(\pm L\).
For every branch, its transverse derivatives are continuous in the
polar-pair tilt, shape, radial and transverse coordinates, and vanish at
zero tilt, zero shape and zero transverse coordinates by
\eqref{eq:transverse-cancellation}. In the edge chart the tilt is bounded
by a fixed multiple of \(A_0/M+h\), with \(A_0\) independent of \(M\).
Choose \(M\) large first, then outer and inner neighborhoods, and finally
\(h_0\) small. Uniform continuity makes both derivatives smaller than
\(1/4\) in absolute value for every branch on the outer neighborhood;
the inner one keeps all reset segments inside it. The maximum
\(F\) of these branches has the same Lipschitz bound. Combining it with
\eqref{eq:lower-wedge} yields
\begin{equation}\label{eq:reset}
 c_K(P)\ge Q+S+F(Q,S,0,0)
             +\tfrac14(|\xi|+|\zeta|).
\end{equation}
This argument allows an \(O(1/M)\) fixed-small tilt of a polar pair.
Differentiation is in transverse coordinates for a fixed body, not in a
shape ratio such as \(c/\sigma\). At each reset used below the ray passes
through an actual body vertex, so its true gauge at radius \(Q\) or \(S\)
equals that radius.

\section{The split chart}\label{sec:split}

For \eqref{eq:split}, let \(\theta=g/d\). The exact polar forms are
\begin{equation}\label{eq:split-normals}
 \begin{aligned}
 n_0&=(1,-a/(1+b)),&n_1&=(-b/(1+a),1),\\
 n_2&=(-(1-d)/(1-g),1),&n_3&=(-1,\theta).
 \end{aligned}
\end{equation}
The gauge is \(\max_{0\le i\le3}|n_i\cdot x|\). The first three forms are
\(O(h)\) from the old polar vertices. The fourth stays bounded by
\eqref{eq:split-cone}, even if \(d\) is arbitrarily small.

\subsection{Ordinary orientations and independent contacts}

Orientations \(0,2\) use the lower polar pairs
\((n_1,n_2)\), \((-n_0,-n_1)\), respectively. They are uniformly \(O(h)\)
from their limiting pairs, so \eqref{eq:reset} applies. Their reset rays and
selected star forms are
\[
 \begin{array}{c|c|c|c}
 j&q&s&\text{star forms}\\ \hline
 0&Qe_2&-Se_2&n_0,-n_0\\
 2&-Qv&Sv&n_2,-n_2 .
 \end{array}
\]
The fixed contact list in row \(0\) is \((v,-e_1,-v,e_1)\); independently
replace \(-e_1\) by \(w\) at one star and \(e_1\) by \(-w\) at the other.
In row \(2\) the fixed list is \((-e_1,-e_2,e_1,e_2)\), with the same
independent replacements. The first-order selected star corrections are
obtained from the following table; entries are multiplied by \(z/L^2\):
\begin{equation}\label{eq:branch-table}
 \begin{array}{c|c|c|c}
 j&\text{fixed baseline}&\text{moving increment at }p^*
                             &\text{moving increment at }r^*\\ \hline
 0&-a+2b&d-gS&d-gQ\\
 2&-a-b+(g-d)L&Q(d-g)-d&S(d-g)-d .
 \end{array}
\end{equation}
These are ordinary first variations of uniformly nonsingular two-line
systems. One can check them directly using
\[
 p^*=q+(h_A-q)
 \frac{\det(s-q,h_D-s)}{\det(h_A-q,h_D-s)}.
\]
All variables \(a,b,g,d\) are actual small coordinates. There is no \(g/d\)
in these systems.

For sign clarity, define the inward side residual
\(\det(P_{i+1}-P_i,x-P_i)\). Positive residual is slack. A negative
omitted-contact residual selects a positive increment in the lower bound.
In row \(0\), starting instead with both moving contacts, the baseline is
\(z[-a+2b+2d-gz]/L^2\); the omitted fixed residuals have linear terms
\(z(d-gS)/L\), \(z(d-gQ)/L\). In row \(2\), the omitted moving residuals
at the fixed contacts have terms
\(z[d-Q(d-g)]/L\), \(z[d-S(d-g)]/L\).

Taking all four independent branch choices in \eqref{eq:branch-table} gives
\begin{align}
 f_0(Q,S)&=\frac z{L^2}
       [-a+2b+(d-gQ)_++(d-gS)_+],\label{eq:f0}\\
 f_2(Q,S)&=\frac z{L^2}
       [-a-b+(g-d)L+(Q(d-g)-d)_++(S(d-g)-d)_+].
       \label{eq:f2}
\end{align}
Here \(x_+=\max(x,0)\). Each expression is symmetric and convex in \(Q\)
on \(Q+S=z\), so its value is at least the centered one. Thus the actual
lower costs in these orientations are at least
\(G(z)+h_j(z)-O(h^2)\), where
\begin{align}
 h_0(z)&=\frac z{L^2}[-a+2b+(2d-gz)_+],\label{eq:split-h0}\\
 h_2(z)&=\frac z{L^2}
   [-a-b+\max\{(g-d)L,-g-d\}].\label{eq:split-h2}
\end{align}
The errors are uniform: all finitely many branch functions are rational
with denominators bounded away from zero on the fixed neighborhoods.
Finite maxima preserve a common quadratic Taylor error.

\subsection{The full plateau objective}

We use the full-cost clipping principle of
\cite[Section~4.2]{NoLinearGap}, now uniformly in the contact ratio.
The remaining orientation uses
\begin{equation}\label{eq:plateau-coordinates}
 q=(-Q+\theta y,y),\qquad s=(S-\theta Y,-Y)
\end{equation}
and contacts \((e_2,-v,-e_2,v)\), with selected star forms \(n_1,-n_1\).
The forms \(n_3,-n_0,n_2\) give
\begin{equation}\label{eq:plateau-wedge}
 N_K(q)-Q\ge \max\{0,-A y,D_p(y-dQ)\},\qquad
 A=\theta-\frac a{1+b}>0,\quad D_p=\frac{1-\theta}{1-g}>0.
\end{equation}
The reflected formula holds for \(s,Y,S\). The zero-excess interval is
\([0,dQ]\), from \(-Qe_1\) to \(Qw\). Points on it, divided by \(Q\),
lie on the actual facet \([-e_1,w]\), so their full gauges also equal \(Q\).

Let \(F\) be the smooth selected star sum. At the unperturbed contacts,
while retaining bounded \(\theta\) as an auxiliary variable,
\begin{equation}\label{eq:plateau-star-slope}
 F_y=F_Y=\frac{2\theta-1}{L^2}.
\end{equation}
Indeed the ordinary radial coordinates are
\(Q_c=Q+(\tfrac12-\theta)y\),
\(S_c=S+(\tfrac12-\theta)Y\). The transverse variations cancel by
\eqref{eq:transverse-cancellation}, while the derivative of the radial
star sum \(2z/(z-1)\) is \(-2/L^2\). Alternatively the two positive-star
equations at \(a=b=0\) are
\[
 \begin{aligned}
 (1-y)p_x-(Q-\theta y)p_y&=-Q+\theta y,\\
 (1+Y)p_x+(S-1-\theta Y)p_y&=S+(1-\theta)Y.
 \end{aligned}
\]
For \(r\), they are
\[
 \begin{aligned}
 (-1-y)r_x+(1-Q+\theta y)r_y&=Q+(1-\theta)y,\\
 (-1+Y)r_x+(S-\theta Y)r_y&=-S+\theta Y.
 \end{aligned}
\]
Their derivatives at \(y=Y=0\) give
\[
 \begin{array}{c|cc}
 &\partial_y&\partial_Y\\ \hline
 p_y&-(Q-\theta)/L^2&(S+\theta-1)/L^2\\
 r_y&(1-Q-\theta)/L^2&(S-\theta)/L^2 ,
 \end{array}
\]
which proves \eqref{eq:plateau-star-slope}.

The exact derivatives differ from \eqref{eq:plateau-star-slope} by
\(O(h+|y|+|Y|)\), uniformly for the admissible bounded \(\theta\).
At zero shape error the full exterior slopes are
\[
 \frac{2\theta-1}{L^2}-\theta,\qquad
 \frac{2\theta-1}{L^2}+1-\theta.
\]
For \(0\le\theta\le1\), condition \eqref{eq:L-window} bounds the first
by \(-3/7\) above and the second by \(3/7\) below. The admissible extension
\(\theta\ge-O(h)\), the small shape error and small transverse intervals
therefore preserve the bounds \(<-1/4\), \(>1/4\). This explains the
importance of restricting the radial \emph{sum}. Smallness of \(A\) or
\(D_p\) is harmless because the star term supplies the remaining slope.

Choose the outer neighborhood first and the inner one so all clipping
segments remain inside it. Clip \(y\) to \([0,dQ]\), then \(Y\) to
\([0,dS]\). Integrating the full exterior slopes shows that this can
only decrease the lower objective. Clipping \(F\) alone would not be valid:
its own limiting slope \((2\theta-1)/L^2\) changes sign on \([0,1]\).
On the clipped box set \(y=du\), \(Y=dt\). Then
\begin{equation}\label{eq:clipped-coordinates}
 q=(-Q+gu,du),\qquad s=(S-gt,-dt),\qquad
 0\le u\le Q,\quad0\le t\le S.
\end{equation}
The ratio \(\theta\) has disappeared before Taylor expansion.
The contact systems are now smooth rational functions of
\(a,b,g,d,u,t,Q,S\), with uniformly nonsingular denominators on a compact
box. Their first-order star correction is
\[
 \frac{z(2a-b)+(2g-d)(u+t)}{L^2}.
 \]
The two radial gauges contribute \(Q+S\). Minimizing over
\(0\le u+t\le z\) gives the lower function
\begin{equation}\label{eq:split-h1}
 h_1(z)=\frac z{L^2}[2a-b+\min\{0,2g-d\}]
\end{equation}
with one uniform \(O(h^2)\) remainder, also when \(d\ll h\).
No estimate involving \(h^2/d\) is used.

\section{Insertion along an edge}\label{sec:edge}

For \eqref{eq:edge}, define the exact positive height and determinant
\begin{equation}\label{eq:edge-height}
 \eta=c-\frac{a\sigma}{1+b}>0,\qquad
 \nu=(1+b)c-a\sigma=(1+b)\eta>0,\qquad
 D=(1+c)(1+b)-(1+a)\sigma>0.
\end{equation}
Here \(\nu\) is the new consecutive turn and \(D=\det(w,v)\). The
linearized height \(c-a\sigma\) can be negative by \(O(h^2)\); it is the
exact height \(\eta\) that will enter the comparison.

The two split forms of the moving hexagon normal, and the other forms, are
\begin{equation}\label{eq:edge-normals}
 \begin{gathered}
 n_0=(1,-a/(1+b)),\qquad n_1=(-b/(1+a),1),\qquad n_2=(-1,1),\\
 n_l=(1,-c/\sigma),\qquad n_u=((1+b-\sigma),(c-a))/D.
 \end{gathered}
\end{equation}
The octagon gauge is \(\max\{|n_l\cdot x|,|n_u\cdot x|,
|n_1\cdot x|,|n_2\cdot x|\}\). The factored comparison of
\cite[equation~(27)]{NoLinearGap}, by direct subtraction, gives
\begin{equation}\label{eq:edge-differences}
 \begin{aligned}
 n_l-n_0&=(0,-\eta/\sigma),\\
 n_u-n_0&=\frac{\eta}{D}(-(1+b),1+a),\\
 (n_l-n_u)\cdot(x,y)
   &=\frac{\nu}{\sigma D}\{\sigma x-(1+c)y\}.
 \end{aligned}
\end{equation}
Since \(Mh\le\sigma\le1-Mh\), the two deviations from \(n_0\)
are \(O(1/M)+O(h)\). This is sufficiently small for a uniform ordinary
reset, but is not a quadratic Taylor estimate.

\subsection{The two endpoint cusps}

The ordinary lower pairs and reset data are
\[
 \begin{array}{c|c|c|c|c}
 j&\text{polar pair}&q&s&\text{contact list}\\ \hline
 1&(n_2,-n_l)&-Qe_1&Se_1&(e_2,-v,-e_2,v)\\
 2&(-n_u,-n_1)&-Qv&Sv&(-e_1,-e_2,e_1,e_2).
 \end{array}
\]
The selected star forms are \(n_1,-n_1\) and \(n_2,-n_2\).
The lower wedge \eqref{eq:lower-wedge} is valid even if another form is
active. A sufficiently large fixed \(M\) makes the coordinate tilt small
enough for \eqref{eq:reset}. At the reset the selected contact and star
formulas depend only on \(a,b\), not on \(c/\sigma\) or
\(\eta/(1-\sigma)\). Their uniform lower costs are consequently
\(G(z)+h_j(z)-O(h^2)\), where
\begin{equation}\label{eq:edge-h12}
 h_1(z)=\frac z{L^2}(2a-b),\qquad
 h_2(z)=-\frac z{L^2}(a+b).
\end{equation}

\subsection{Discard the unsafe form before expanding}

Orientation \(0\) uses the safe pair \((n_1,n_2)\) and the data
\[
 q=Qe_2,\qquad s=-Se_2,\qquad (v,-e_1,-v,e_1).
\]
Its positive relaxed stars \(p^*,-r^*\) have limiting coordinates
\((z/L,S/L)\), \((z/L,Q/L)\). Their slopes stay uniformly inside
\((0,1)\) on the fixed neighborhoods.

Choose \(\sigma_0>0\) with spare margin so that
\[
 \sigma_0<(1+c)y/x<1-\sigma_0
\]
on both positive star neighborhoods, for all sufficiently small \(h\).
The last identity in \eqref{eq:edge-differences} then has an exact sign:
if \(\sigma<\sigma_0\), retain only \(n_u\), whose denominator \(D\)
is bounded below; if \(\sigma>1-\sigma_0\), retain only \(n_l\), whose
denominator \(\sigma\) is bounded below. In the central region retain both,
independently at the two stars. The discarded form is smaller at those
stars, before any expansion is taken. Thus an apparent error such as
\(h^2/\sigma^2\), which need not be quadratic when \(\sigma\) varies with
\(h\), is never introduced.

For the unsplit form \(n_0\), the positive-star equations are
\[
 (Q-1-b)p_x+(1+a)p_y=Q(1+a),\qquad Sp_x-p_y=S.
\]
The negative star exchanges \(Q,S\). Differentiating these uniformly
nonsingular systems, and including the change in \(n_0\), gives
\(z(-a+2b)/L^2\). For the middle region the two normal increments at
\(p^*\), to uniform error \(O(h^2)\), are
\[
 -\frac{\eta S}{L\sigma},\qquad
 -\frac{\eta Q}{L(1-\sigma)};
\]
exchange \(Q,S\) at \(-r^*\). Their sum after independent maximization is
\begin{equation}\label{eq:edge-convex}
 \frac{\eta}{L}\left[
   \max\!\left\{-\frac S\sigma,-\frac Q{1-\sigma}\right\}
  +\max\!\left\{-\frac Q\sigma,-\frac S{1-\sigma}\right\}
 \right].
\end{equation}
Because \(\eta>0\), this is convex and symmetric at fixed \(z\).
Its centered minimum is
\[
 -\frac{\eta z}{L\max(\sigma,1-\sigma)}.
\]
Near either endpoint the single safe form gives that same sum, with
denominator \(1-\sigma\) or \(\sigma\), before centering. Therefore
\begin{equation}\label{eq:edge-h0}
 h_0(z)=\frac z{L^2}(-a+2b)
        -\frac{\eta z}{L\max(\sigma,1-\sigma)}
\end{equation}
gives a uniform lower cost \(G(z)+h_0(z)-O(h^2)\) throughout the edge chart.
All retained branches have safe denominators. Using exact \(\eta\) in their
first terms changes a linearized expression only by \(O(h^2)\), with no
small denominator multiplying that change.

For completeness, the two other unsplit coefficients in
\eqref{eq:edge-h12} can also be obtained from this row-\(0\) computation
using the bases \((v,-e_1)\), \((e_2,-v)\). The respective moving diagonal
generators have coordinates
\((1/(1+b),(1+a)/(1+b))\) and
\(((1+b)/(1+a),1/(1+a))\); the row-\(0\) linear term becomes \(2a-b\)
and \(-a-b\). No derivative of an endpoint denominator is needed.

\section{Actual centered upper enclosures}\label{sec:upper}

Set \(Q=S=B\). For every orientation choose opposite retained rays
\(s=-q\), opposite star intersections \(r=-p\), and
\(P=(p,q,-p,-q)\). If \(h_A,h_D\) are the first and last selected
contacts, the positive star is
\[
 p=(qh_A)\cap((-q)h_D).
\]
The choices are
\begin{equation}\label{eq:upper-choices}
 \begin{array}{c|c|c|c}
 j&q&h_A&h_D\\ \hline
 0&Be_2&v&e_1\text{ or }-w\\
 1&-Be_1\text{ or }Bw&e_2&v\\
 2&-Bv&-e_1\text{ or }w&e_2.
 \end{array}
\end{equation}
In the split chart, choose \(-w\) in row \(0\) if \(d-Bg\ge0\), and
\(e_1\) otherwise; choose \(-e_1\) in row \(2\) if
\(d-B(d-g)\ge0\), and \(w\) otherwise; choose \(-Be_1\) in row \(1\)
if \(2g-d\ge0\), and \(Bw\) otherwise. Either choice is permitted at an
equality. In the edge chart always take the moving-hexagon choices
\((Be_2,v,e_1)\), \((-Be_1,e_2,v)\), \((-Bv,-e_1,e_2)\).

We check separately the true gauges and containment. A contact construction
with a small containment deficit is not yet an admissible upper enclosure.

\subsection{True star gauges}

In the split chart the positive stars in row \(0\) lie in a fixed cone
\(x>y>0\). The only disappearing gauge gap satisfies the exact inequality
\[
 (-n_3-n_0)\cdot p=
 \left(\frac a{1+b}-\theta\right)p_y<0.
\]
In row \(2\), \(p_x<0<p_y\), and
\[
 (n_3-n_2)\cdot p=
 -(1-\theta)\left(p_y+\frac{d p_x}{1-g}\right)<0.
\]
The bracket has a uniform positive lower bound. The other signs of \(n_3\)
and the remaining forms have strict limiting gaps. In row \(1\), both
\(p_x\) and \(p_y-p_x\) have positive uniform lower bounds. At the limit,
\[
 \sup_{0\le\theta\le1}|-p_x+\theta p_y|
   =\max\{p_x,p_y-p_x\}<p_y,
\]
with a uniform margin stable under the admissible \(O(h)\) extension of the
\(\theta\)-interval. Thus the positive star gauges in the three rows are
actually \(n_0,n_1,n_2\), respectively. Opposite stars follow by symmetry.
This replaces an invalid appeal to a uniform \emph{strict} limiting gap
at \(\theta=0,1\).

Here is a compact check of the remaining limits. Write
\(U=T/\rho\). At \(H\) the selected star value is \(U\);
the other two old absolute polar values are \(U/2\).
For \(0\le\theta\le1\), the new-form gaps and split incidences are
\[
\begin{array}{c|c|c|c}
j&p_j&U-|n_3\cdot p_j|&\text{zero/positive incidences}\\ \hline
0&(U,U/2)&\theta U/2&6/26\\
1&(U/2,U)&\ge U/2&4/28\\
2&(-U/2,U/2)&(1-\theta)U/2&6/26 .
\end{array}
\]
The incidence counts use the eight-slot split limiting list; four zeros
in every row are prescribed contacts. All nonzero inward residuals are
at least \(\rho/4\), every side's origin residual is \(UB\), and each
corner turn is \(2UB\). For example, the row-\(0\) side residuals are
\(U[B-(B-1)x-y]\), \(U[B-Bx+y]\); on the old generators their least
positive value is \(U(B-1)=\rho/4\). Central reflection and \(R^j\),
which preserve determinants and permute \(H\), give the other entries.
The two vanishing gauge gaps are handled by the exact inequalities above;
all other strict gaps persist by continuity.

For edge rows \(1,2\), the same strict gaps persist because the split
normals have a fixed-small \(O(1/M)\) tilt. In row \(0\), the actual gauge
is the maximum of the safe forms identified in
Section~\ref{sec:edge}. Their values are positive there; the other signed
forms retain strict gaps. The radial endpoints in all rows are multiples
of actual body vertices and have gauge \(B\).

\subsection{Containment in the edge chart}

At \(H\), number its vertices from zero in cyclic order
\(e_1,(1,1),e_2,-e_1,-(1,1),-e_2\). In unnormalized inward determinant
units the centered constructions have the following incidences:
\begin{equation}\label{eq:incidence-table}
 \begin{array}{c|c|c}
 j&\text{zero generator on }pq,qr,rs,sp&
 \displaystyle\min_{\text{four sides}}
       \bigl(\mathcal D(e_1)+\mathcal D((1,1))\bigr)\\ \hline
 0&1,\ 3,\ 4,\ 0&1+\rho/2\\
 1&2,\ 4,\ 5,\ 1&\rho/4\\
 2&3,\ 5,\ 0,\ 2&\rho/4 .
 \end{array}
\end{equation}
Here \(\mathcal D(x)\) denotes that side's inward residual. For example, in the base
configuration the \(pq,sp\) residuals multiplied by \(L/z\) are
\[
 B-(B-1)x-y,\qquad B-Bx+y.
 \]
Reflection and \(R^j\) supply the other entries of
\eqref{eq:incidence-table}. All noncontact old-generator residuals and all
corner turns are strictly positive, and every side support at the origin
is positive.

The residual at \((1,\sigma)\) linearly interpolates the two endpoint
residuals. Both are nonnegative and their sum is at least \(\rho/4\);
therefore every limiting side gives
\[
 \mathcal D((1,\sigma))\ge\frac{\rho}{4}\min(\sigma,1-\sigma).
\]
The moving-hexagon constructions vary smoothly by \(O(h)\), independently
of \(M\), and the actual point has first coordinate \(1+O(h)\).
Every additional residual is consequently at least
\[
 \frac{\rho}{4}\min(\sigma,1-\sigma)-A_1h
\]
for a constant \(A_1\) independent of \(M\). Taking \(M>8A_1/\rho\)
proves feasibility throughout the edge chart. Genuine corners persist.
The gauge calculations then give a centered upper of cost
\begin{equation}\label{eq:upper-model}
 C_*+h_j(T)+O(h^2),\qquad j=0,1,2.
\end{equation}

\subsection{Quadratic containment repair in the split chart}

The split vertex lists in \eqref{eq:upper-choices} are smooth rational
functions of \(a,b,g,d\) on fixed neighborhoods; no \(g/d\) occurs.
There are \(32\) side/generator incidences. In rows \(0,2\), four are
prescribed exact contacts, two additional ones have zero limiting slack,
and the other \(26\) have positive limits. In row \(1\), four are exact
and \(28\) have positive limits; its unused pair tends to the points
\(\pm e_1\), strictly inside the limiting centered quadrilateral.

In row \(0\) the competing-ray sign is exact, proportional to \(Bg-d\).
In row \(2\) the distinction between its linear test and actual containment
is worth displaying. Put \(X=B(1+a)\), \(\widehat Y=B(1+b)\). The fixed side through
\(q=(-X,-\widehat Y)\), \(f=-e_1\) has support-one functional
\(\ell_f=(-1,(X-1)/\widehat Y)\). Its excess at \(w\) is
\begin{equation}\label{eq:fixed-excess}
 E_f=\ell_f(w)-1
 =\frac{(X-1)d-\widehat Yg}{\widehat Y}
 =-\frac{d-B(d-g)+B(bg-ad)}{\widehat Y}.
\end{equation}
For the alternative moving side, the excess at the omitted fixed point is
\begin{equation}\label{eq:moving-excess}
 -\frac{\widehat Y E_f}{\widehat Y(1-g)+Xd}.
\end{equation}
Both denominators have positive uniform limits. Choosing the branch by
the sign of \(d-B(d-g)\) therefore leaves at worst \(O(h^2)\) excess.
The residual table \eqref{eq:branch-table} gives the same conclusion for
the finitely many additional zero-limit incidences. All other slacks
and turns persist uniformly.

This repair can be necessary even on a strict side of a switch. For example,
take
\begin{equation}\label{eq:repair-example}
 a=d=t,\qquad b=0,\qquad
 g=(1-1/B)t+\gamma t^2,\qquad \gamma=0\text{ or }\tfrac12.
\end{equation}
These are genuine split octagons for small \(t>0\). The branch test is
\(d-B(d-g)=B\gamma t^2\), so it selects fixed in both cases.
But \eqref{eq:fixed-excess} gives \(E_f=(1-\gamma)t^2>0\).
The vertex \(w\) and its opposite are missed, including when the branch
test is strictly positive. At \(t=1/64\), exact side tests give smallest
concentric dilation factors \(4097/4096\), \(8193/8192\) for these two
selected quadrilaterals. These are repairs of those candidates, not values
of either index.

For the general repair, write the four side inequalities of a selected
centered polygon as \(u_i\cdot x\le b_i\), with unit normals.
Edge lengths and side supports have positive uniform lower bounds, so
the preceding determinant errors imply
\[
 u_i\cdot v_k\le b_i+A_2h^2,\qquad b_i\ge r_0>0
\]
for every body generator \(v_k\). Consequently
\[
 K\subset (1+A_2h^2/r_0)P.
\]
This single centered dilation repairs all sides, preserves genuine corners
and preserves the raywise gauge comparisons. Gauge homogeneity changes the
bounded cost by only \(O(h^2)\). Equation~\eqref{eq:upper-model} follows for
the split chart as well. No universal raw-feasibility assertion is used,
at a tie or near one.

\section{Uniform radial optimization and the intrinsic bound}\label{sec:finish}

The preceding lower reductions apply to every actual minimizer in its
localized orientation \(j\). In either chart they give
\begin{equation}\label{eq:all-min-lower}
 c_K(P)\ge G(z)+h_j(z)-A_3h^2.
\end{equation}
We make explicit the order of the choices underlying this uniform error.
Start with the anchor constants, compact limiting equality family and
three centered configurations. Their nonzero contact determinants,
positive duals and coordinate inverses admit common fixed tolerances.
Choose \(M\) large enough for the required polar tilt and the centered
edge slack in Section~\ref{sec:upper}; that slack constant is independent
of \(M\). Next choose the outer neighborhoods, including the narrow
radial interval \eqref{eq:radial-collar}--\eqref{eq:L-window}, and then
the inner neighborhoods whose reset and clipping segments stay inside.
Finally choose \(h_0\) sufficiently small for those choices and for the
fixed split-coordinate bound \(A_Mh\).

All retained contact systems have common bounded second derivatives on
these neighborhoods. In the plateau, Taylor expansion occurs only after
\eqref{eq:clipped-coordinates} removes the potentially singular ratio.
In the edge row \(0\), the unsafe form is removed by
\eqref{eq:edge-differences} before expansion. In the other edge rows,
ratios enter only the fixed-small coordinate tilt before reset; the
reduced formulas have no endpoint denominator. Thus the error in
\eqref{eq:all-min-lower} is uniform, rather than a fixed-direction
remainder whose constant might diverge.

Every displayed \(h_j\) has magnitude \(O(h)\) and Lipschitz constant
\(O(h)\) in \(z\), on the narrow radial interval. Positive parts and
finite maxima or minima preserve this estimate. In the edge formula
\(\max(\sigma,1-\sigma)\ge1/2\). The radial square argument of
\cite[equation~(12)]{NoLinearGap}, using \eqref{eq:radial-square},
gives fixed constants \(a_0,A_4>0\) such that
\begin{align}
 G(z)+h_j(z)-A_3h^2
 &\ge C_*+h_j(T)+a_0(z-T)^2-A_4h|z-T|-A_3h^2 \notag\\
 &\ge C_*+h_j(T)-A_5h^2.\label{eq:complete-square}
\end{align}
No assumption \(z-T=O(h)\) is needed. Combining all orientations with
the matching feasible centered uppers \eqref{eq:upper-model} yields
\[
 V(K)\ge C_*+\min_jh_j(T)-A_5h^2,\qquad
 W(K)\le C_*+\min_jh_j(T)+A_6h^2.
\]
Together with \(V\le W\), this proves a common bound
\begin{equation}\label{eq:normalized-gap}
 0\le W(K)-V(K)\le A_7h^2
\end{equation}
for every genuine octagon satisfying \eqref{eq:sandwich}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(\delta=d_{\rm BM}(K,H)-1\). For any sufficiently small
\(\epsilon>\delta\), choose \(A\) with
\(H\subset AK\subset(1+\epsilon)H\). Dividing \(A\) by
\(1+\epsilon/2\) gives
\[
 (1-h)H\subset A'K\subset(1+h)H,\qquad
 h=\frac{\epsilon}{2+\epsilon}.
\]
Apply \eqref{eq:normalized-gap} and linear invariance, then let
\(\epsilon\downarrow\delta\). Since \(h\le\epsilon/2\), a fixed multiple
of \(\delta^2\) results. No attainment of the Banach--Mazur infimum is
assumed. The same passage forces gap zero if \(\delta=0\).
\end{proof}

\begin{corollary}[Sharp order]\label{cor:sharp}
Assume \textup{(H1)--(H2)} and the additional quadratic-gap family theorem
of \cite[Theorem~2.1]{QuadraticGap}. The order \(2\) in
Theorem~\ref{thm:main} cannot be replaced by a uniform \(o(\delta^2)\)
bound or by a power \(\delta^p\) with \(p>2\).
\end{corollary}

\begin{proof}
That theorem gives the genuine family with representatives
\[
 e_1,\quad e_2,\quad(1-9\varepsilon,1-20\varepsilon),
                 \quad(-1+20\varepsilon,40\varepsilon),
\]
and expansions
\[
 \begin{aligned}
 W(K_\varepsilon)-V(K_\varepsilon)
   &=c\varepsilon^2+O(\varepsilon^3),
       &c&=\frac{319\sqrt2}{8}-55>0,\\
 V(K_\varepsilon)&=C_*+k\varepsilon+O(\varepsilon^2),
       &k&=\frac{9\sqrt2-11}{2}>0.
 \end{aligned}
\]
The coefficient signs follow by squaring the positive quantities:
\(2\cdot319^2>440^2\), \(2\cdot9^2>11^2\).
Matching generators gives Hausdorff error \(O(\varepsilon)\), hence
\(\delta(K_\varepsilon)=O(\varepsilon)\).
Conversely, if \(H\subset AK\subset\lambda H\), a \(\lambda\)-dilated
\(H\) enclosure and \(N_{AK}\le N_H\) give \(V(K)\le\lambda C_*\).
The upper half \(V(H)\le C_*\) used here follows directly from
\(\overline P(B,B)\), whose \(H\)-cost is \(C_*\).
Taking the infimum in \(\lambda\) proves
\[
 \delta(K_\varepsilon)\ge
 \frac{V(K_\varepsilon)}{C_*}-1
 =\frac{k}{C_*}\varepsilon+O(\varepsilon^2).
\]
Thus intrinsic distance is comparable to \(\varepsilon\), and the positive
gap is bounded below by a positive multiple of \(\delta(K_\varepsilon)^2\).
This excludes the asserted improvements. The sharpness family theorem is
an additional conditional import for this corollary only; it is not used
in proving the uniform upper bound.
\end{proof}

The remaining quantitative questions are the best local constant and an
effective radius. Extending the argument to more vertex pairs would also
require a new coverage and cost comparison; the octagon charts above do
not establish that extension.